\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,enumitem}
\usepackage[authoryear,round]{natbib}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\usepackage{url}
\usepackage{xurl}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathcal E}
\newcommand{\M}{\mathcal M}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\id}{\operatorname{id}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\title{Forgetting a mark in the Charney--Lee category is proper,
\newline and smooth only over the three-pointed sphere}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
Claude Opus~5.5 (Anthropic) at effort max}
\date{10 December 2026}
\hypersetup{
 pdftitle={Forgetting a mark in the Charney--Lee category is proper, and smooth only over the three-pointed sphere},
 pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Opus 5.5 (Anthropic) at effort max}
}
\begin{document}
\maketitle
\begin{abstract}
In the entrance Charney--Lee category, forgetting one labelled mark is Grothendieck proper for every stable target and Grothendieck smooth exactly for the three-pointed sphere. We compute every outgoing lifting category of the opposite exit functor: its nerve is contractible except when a rational bridge is contracted and its image node is smoothed, when the category is $B\Z$. Incoming lifts are contractible refinement posets built from the fibre trees of Kent, Leininger and Schleimer. Hence right Kan extensions are computed on strict fibres for all complete coefficients, whereas left Kan extensions to spaces have this property for all diagrams only over the three-pointed sphere.
\end{abstract}

\section{The result and its context}
This paper computes the categorical obstruction to smoothing a node after forgetting a marked point.
Throughout, marked points are labelled, surfaces are oriented, and a stable type means a pair of integers $g,n\geq0$ with $2g-2+n>0$.
In positive genus, $\overline\M_{g,n}^{\mathrm{an}}$ denotes the analytic moduli \emph{stack}, with its isotropy groups, rather than its coarse space.

Fix a surface $S$ of type $(g,n)$ and let $\Gamma_{g,n}$ be its pure mapping class group.
An essential multicurve is a finite set of isotopy classes of pairwise disjoint, nonisotopic simple closed curves, none bounding a disc with at most one marked point.
The empty multicurve is allowed.
For such a multicurve $\sigma$, write $\Delta_\sigma$ for the subgroup generated by its positive Dehn twists.
Define a category $\E_{g,n}$ by
\begin{equation}\label{eq-exit-category}
 \Hom_{\E_{g,n}}(\sigma,\tau)
 =\{a\in\Gamma_{g,n}:a\sigma\supseteq\tau\}/\Delta_\sigma,
 \qquad [b][a]=[ba].
\end{equation}
The quotient is by right multiplication.
The direction of an arrow is from more nodes to fewer nodes.
Set $T_{g,n}=\E_{g,n}^{\op}$.
Forgetting the last marked point gives a homomorphism $\phi:\Gamma_{g,n+1}\to\Gamma_{g,n}$ and a map $q$ on multicurves, which deletes curves becoming peripheral and identifies curves becoming isotopic.
We will verify that these define a functor
\[
 Q:\E_{g,n+1}\longrightarrow\E_{g,n},\qquad
 Q(\sigma)=q\sigma,\quad Q([a])=[\phi(a)].
\]

\begin{theorem}\label{thm-exit-main}
For every stable target type $(g,n)$, the functor $F=Q^{\op}:T_{g,n+1}\to T_{g,n}$ is $W_\infty$-proper.
It is $W_\infty$-smooth if and only if $(g,n)=(0,3)$.
In particular, forgetting a mark $T_{0,n+1}\to T_{0,n}$ is not $W_\infty$-smooth for any $n\geq4$.
For each such $n$, a lifting category over the boundary divisor with partition $\{1,2\}\mid\{3,\ldots,n\}$ is equivalent to the one-object groupoid $B\Z$.
\end{theorem}

Here $W_\infty$ is the class of functors inducing weak homotopy equivalences of nerves.
We use Grothendieck's categorical terminology: a functor is smooth when all its incoming lifting categories have weakly contractible nerves, and proper when all its outgoing lifting categories do.
These are the usual equivalent characterizations for $W_\infty$; see \citet[English translation, Proposition 3.3(d) and Example 3.17]{Maltsiniotis2005}.
Section~\ref{sec-exit-lifts} specifies the categories and their variance.
Thus the theorem concerns universal categorical base change, not smoothness of a morphism of algebraic varieties.
Right Kan extensions along $Q$, with arbitrary complete coefficients, are computed on strict fibres in every stable type. For left Kan extensions to spaces this holds for all diagrams exactly when the target is the three-pointed sphere; a bridge smoothing gives a circle component of the strict-fibre colimit that maps to a point of the Kan extension (Corollary~\ref{cor-exit-kan}).

Jansen identifies $N\E_{g,n}$ with the exit-path $\infty$-category of the stable-graph stratification of $\overline\M_{g,n}^{\mathrm{an}}$ \citep[Construction 3.18 and Corollary 6.6]{Jansen2023}.
The classical classifying-space comparison is due to \citet[Theorem 1.1]{EbertGiansiracusa2008}, refining \citet{CharneyLee1984}.
The question here is whether the functor that forgets a mark satisfies the lifting criteria for categorical base change; the exit-category identification alone does not decide this.
For genus zero, labelled stable curves have no automorphisms, so the stack agrees with the moduli space.

\paragraph{Proof idea.}
There are two distinct calculations, corresponding to the two directions of a lift.
For an outgoing lift, multiplication by a source twist removes the image of its mapping-class representative.
A vertical isomorphism then makes the lift a literal inclusion of a subset of the starting multicurve.
The remaining arrows are cosets in a free abelian group of twists.
This gives a complete finite-object presentation of the lifting category.

Only the component bearing the forgotten point can become unstable.
If it is a rational tail, one twist disappears, but an initial object makes the lifting category contractible.
If it is a rational bridge, two twists become one.
When the target arrow smooths the resulting node, their difference survives as an infinite cyclic automorphism group.
All coordinates away from the bridge cancel from the presentation, proving the precise locality needed for the obstruction.

For an incoming lift, normalization gives a poset of multicurve refinements.
The nonperipheral refinements form the face poset of a Bass--Serre tree, as in \citet[Theorem 7.1]{KentLeiningerSchleimer2009}.
Peripheral curves add leaves, and fixing an initial multicurve reduces the calculation to the component containing the forgotten point.
This proves properness.
The mapping-class information is essential in the first calculation: graph incidence alone cannot detect the cyclic stabilizer.

\section{The category and stabilization}
This section verifies the algebraic conventions that enter the lifting calculation.

\begin{lemma}\label{lem-exit-category}
Formula \eqref{eq-exit-category} defines a category in which every endomorphism is invertible.
Moreover, $\Delta_\sigma\cong\Z^{\sigma}$.
\end{lemma}
\begin{proof}
For any mapping class $a$, conjugation sends the twist about $c$ to the twist about $ac$.
If $a\sigma\supseteq\tau$, it follows that $a^{-1}\Delta_\tau a\subseteq\Delta_\sigma$.
Replacing $a$ by $ad$ and $b$ by $be$, for $d\in\Delta_\sigma$ and $e\in\Delta_\tau$, replaces $ba$ by
\[
 be ad=ba(a^{-1}ea)d,
\]
in the same right $\Delta_\sigma$-coset.
Composition is therefore well-defined and associative, and the identity element gives identities.
An endomorphism satisfies $a\sigma\supseteq\sigma$; equality of cardinalities gives equality of the multicurves, and $[a^{-1}]$ is its inverse.

Twists about disjoint curves commute.
To prove their independence, extend $\sigma$ to a pants decomposition.
For each curve $c$ in the decomposition there is a dual essential curve $d_c$ supported in its adjacent one-holed torus or four-holed sphere; it meets $c$ and no other curve of the decomposition.
The elementary annulus calculation gives
\[
 i(T_c^m d_c,d_c)=|m|\,i(c,d_c)^2.
\]
Indeed each crossing arc and each translated crossing arc meet $|m|$ times, and the complementary arcs form no removable bigon.
Every other twist fixes $d_c$.
An identity multitwist must consequently have exponent zero at every $c$.
This proves the free abelian assertion.
\end{proof}

\begin{lemma}\label{lem-exit-stabilization}
The map $\phi$ is surjective, $q(a\sigma)=\phi(a)q\sigma$, and
\[
 \phi(\Delta_\sigma)=\Delta_{q\sigma}.
\]
On these free abelian groups, forgetting one marked point has only the following possibilities: a bijection of coordinates; deletion of one coordinate; or identification of exactly two coordinates by $(u,v)\mapsto u+v$.
The latter two possibilities cannot occur simultaneously.
\end{lemma}
\begin{proof}
A diffeomorphism fixing the original marked points can be isotoped to fix the additional point: move its image to that point along a path avoiding all original marks and use isotopy extension.
This proves surjectivity.
The equality involving $q$ expresses equivariance of forgetting.

Cut the surface along $\sigma$ and pinch each boundary curve to a node.
Every component satisfies the stability inequality $2h-2+s>0$, where $h$ is its genus and $s$ its number of special points.
Only the component containing the new marked point can lose stability.
If it does, it is rational with exactly three special points before forgetting.
Since the target type is stable, the remaining two points consist either of one node and one mark, or of two node branches on distinct nodes.
These give a rational tail and a rational bridge respectively.
Contracting this component does not change the number of special points on any adjacent component; hence no further component destabilizes.

A tail curve becomes peripheral and its twist becomes trivial.
At a bridge, the two boundary curves become isotopic and their positive twists have the same image.
Every other twist maps to the twist about its surviving curve.
Each curve of $q\sigma$ has a preimage, so the induced map on twist groups is surjective.
This proves all the assertions and verifies that $Q$ respects representatives and composition.
\end{proof}

\section{Outgoing lifting categories and locality}\label{sec-exit-lifts}
This section computes the entire lifting category, including its arrows.
For a functor $u:A\to B$, an object $a\in A$ and an arrow $\beta:u(a)\to b$, write $L^+_u(a,\beta)$ for the category whose objects are arrows $f:a\to x$ with $u(x)=b$ and $u(f)=\beta$.
A morphism from $f:a\to x$ to $f':a\to x'$ is an arrow $h:x\to x'$ such that $u(h)=\id_b$ and $hf=f'$.
An incoming lift category $L^-_u(a,\beta)$, for $\beta:b\to u(a)$, has objects $f:x\to a$ over $\beta$ and triangles $f'h=f$ over $\id_b$.
Opposition exchanges the two constructions.

\begin{proposition}\label{prop-exit-presentation}
Let $\sigma$ be an upstairs multicurve, put $\tau=q\sigma$, and take $\eta\subseteq\tau$.
Set
\[
 H_{\sigma,\eta}=\{d\in\Delta_\sigma:\phi(d)\in\Delta_\eta\}.
\]
The category $L^+_Q(\sigma,[1]:\tau\to\eta)$ is equivalent to the category with objects the subsets $s\subseteq\sigma$ satisfying $qs=\eta$ and morphisms
\begin{equation}\label{eq-exit-presentation}
 \Hom(s,t)=
 \begin{cases}
 H_{\sigma,\eta}/\Delta_s,&s\supseteq t,\\
 \varnothing,&s\not\supseteq t.
 \end{cases}
\end{equation}
Composition is induced by addition in the free abelian twist group.
Every outgoing lifting category is equivalent to one of these.
\end{proposition}
\begin{proof}
Represent a general arrow $\beta:q\sigma\to\eta$ by $b$ and choose $\widetilde b$ with $\phi(\widetilde b)=b$.
Replace $\sigma$ by $\widetilde b\sigma$ and a lift represented by $a$ by the arrow represented by $a\widetilde b^{-1}$ with the same target. This replaces $\beta$ by the inclusion $[1]:bq\sigma\to\eta$.
Multiplication by $[\widetilde b]$ and its inverse give inverse equivalences of lifting categories.
It remains to consider the displayed inclusion.

An object of this lift category is represented by $a$ with $a\sigma\supseteq\rho$, $q\rho=\eta$ and $\phi(a)\in\Delta_\tau$.
By Lemma~\ref{lem-exit-stabilization}, choose $d\in\Delta_\sigma$ with $\phi(d)=\phi(a)^{-1}$.
Replacing $a$ by $ad$ does not change its arrow and makes $\phi(a)=1$.
The vertical isomorphism represented by $a^{-1}$ carries the object to the inclusion $[1]:\sigma\to s$, with $s=a^{-1}\rho\subseteq\sigma$ and $qs=\eta$.
These normalized objects therefore form an essentially surjective full subcategory.

A morphism between normalized objects is represented by $h$ with $hs\supseteq t$.
The triangle condition, as an equality of right $\Delta_\sigma$-cosets, is precisely $h\in\Delta_\sigma$.
Such a twist fixes every component of $\sigma$, so incidence is equivalent to $s\supseteq t$.
The condition of lying over the identity of $\eta$ is $\phi(h)\in\Delta_\eta$.
The arrow in $\E_{g,n+1}$ is determined modulo its source twist group $\Delta_s$.
This proves \eqref{eq-exit-presentation}.
For $s\supseteq t\supseteq r$, the inclusion $\Delta_t\subseteq\Delta_s$ makes addition well-defined modulo $\Delta_s$, so the description also respects composition.
\end{proof}

\begin{corollary}\label{cor-exit-classification}
Every outgoing lift category for $Q$ has contractible classifying space except when the extra point lies on a contracted rational bridge and the downstairs arrow smooths the image node.
In that case it is equivalent to $B\Z$.
\end{corollary}
\begin{proof}
Use the presentation of Proposition~\ref{prop-exit-presentation} and the three coordinate types of Lemma~\ref{lem-exit-stabilization}.
In the bijective case, the subset $s$ is forced, and $H_{\sigma,\eta}=\Delta_s$, so the category has one object and its identity.
For a deleted coordinate, choose $s_{\max}$ to contain that coordinate and all coordinates mapping to $\eta$.
Then $H_{\sigma,\eta}=\Delta_{s_{\max}}$, and $s_{\max}$ contains every other permitted subset.
It is therefore initial.
For a duplicated coordinate whose image belongs to $\eta$, include both preimages in $s_{\max}$; the same argument makes it initial.

If the duplicated image is absent from $\eta$, neither preimage belongs to any permitted subset.
All other coordinates are forced, so there is just one object $s$.
In this case
\[
 H_{\sigma,\eta}/\Delta_s
 \cong\{(u,v)\in\Z^2:u+v=0\}
 =\Z(1,-1).
\]
The category is $B\Z$.
The two destabilizations cannot coexist, so the cases are exhaustive.
\end{proof}

\begin{proposition}[Locality at a bridge]\label{prop-exit-locality}
In the exceptional case of Corollary~\ref{cor-exit-classification}, deleting every twist coordinate away from the bridge induces an equivalence from the global lifting category to the lifting category of the normal plumbing map
\[
 (u,v)\longmapsto uv.
\]
The equivalence identifies the loop generator with the difference of the two bridge meridians.
It is unaffected by any additional smooth component parameters.
\end{proposition}
\begin{proof}
Write $\sigma=R\sqcup\{c_1,c_2\}$, where the last two curves bound the bridge annulus.
The map $q$ is injective on $R$, and $qc_1=qc_2=c$.
If $c\notin\eta$, the unique allowed subset is the inverse image $s\subseteq R$ of $\eta$.
The coordinate decomposition is
\[
 H_{\sigma,\eta}
 =\Z^{s}\oplus\Z(T_{c_1}-T_{c_2}),
 \qquad \Delta_s=\Z^{s}.
\]
Thus forgetting the first summand gives an isomorphism on the normalized lifting categories, not only a homotopy equivalence of their realizations.

The local formula can also be read directly from plumbing.
Give the rational bridge a coordinate $z$ with its two nodes at $0$ and $\infty$, and put $w=z^{-1}$ near $\infty$.
The two gluing relations are $xz=u$ and $wy=v$.
Eliminating $z,w$ gives $xy=uv$, the node equation after contraction.
A positive circuit about either $u=0$ or $v=0$ therefore gives the same circuit about the downstairs node parameter.
In the corresponding exit categories, the outgoing lift from the corner to the open stratum is the one-object groupoid
\[
 B\ker(\Z^2\longrightarrow\Z)=B\Z.
\]
The inclusion into the global lift sends its two meridians to $T_{c_1},T_{c_2}$ and hence induces exactly the preceding isomorphism on the normalized presentation.
Independent smooth parameters give identity factors in this functor.
For any functor $u$ and any category $D$, a lift for $u\times\id_D$ over $(\beta,\delta)$ has its second object and arrow fixed by $\delta$; its second vertical arrow must be an identity.
Its lifting category is consequently isomorphic to the lift category for $u$.
This proves the last assertion.
\end{proof}

\begin{proof}[The nonsmoothness assertion of Theorem~\ref{thm-exit-main}]
Every stable type other than $(0,3)$ has an essential simple closed curve $c$.
For genus zero choose a partition into two subsets of size at least two.
For positive genus choose a nonseparating curve; in the once-punctured torus this is still essential.
Put the extra point in a narrow annulus around $c$ and take its two boundary curves $c_1,c_2$.
They are disjoint and nonisotopic upstairs, and each maps to $c$ downstairs.
Set $\sigma=\{c_1,c_2\}$ and use the arrow $[1]:\{c\}\to\varnothing$.
Corollary~\ref{cor-exit-classification} identifies its outgoing lift category with $B\Z$.
Since $H_1(B\Z;\Z)\cong\Z$, this category is not weakly contractible.
Opposition proves that $F$ is not smooth.

When $(g,n)=(0,3)$, the downstairs multicurve category is terminal: there are no essential curves, and a labelled three-pointed sphere has trivial mapping class group.
Every incoming or outgoing lift category for a functor to a terminal category is respectively a slice or a coslice, with a terminal or an initial object.
Thus $F$ is smooth in this case.
For the specified genus-zero divisor take $c$ to separate $\{1,2\}$ from the other labels.
\end{proof}

\section{Incoming lifts and properness}\label{sec-exit-proper}
This section checks the complementary lifting condition.
\begin{lemma}\label{lem-exit-incoming}
After transport by a mapping class downstairs, the category of incoming lifts of $\beta:\eta\to q\sigma$ is equivalent to the poset
\[
 P(\eta;\sigma)=\{\rho\supseteq\sigma:q\rho=\eta\},
\]
ordered by reverse inclusion.
Its nerve is contractible.
\end{lemma}
\begin{proof}
Choose a lift of the mapping-class representative of $\beta$ and transport to the case $\beta=[1]$, so $\eta\supseteq q\sigma$.
An object is $[a]:\rho\to\sigma$ with $q\rho=\eta$ and $\phi(a)\in\Delta_\eta$.
Since $\phi(a)\in\Delta_\eta$, it fixes $\eta$ and represents the identity of $\eta$ in the quotient category, so $q(a\rho)=\eta$.
Thus the isomorphism $[a]:\rho\to a\rho$ is vertical and identifies this lift with $[1]:a\rho\to\sigma$.
A triangle between two such inclusions forces its representative into the source twist group and hence into the identity coset.
It exists exactly when the source multicurve contains the target multicurve.
This gives the asserted equivalence of categories.

First take $\sigma=\varnothing$.
If $\eta=\varnothing$, the empty multicurve is terminal.
Suppose $\eta\ne\varnothing$ and omit for a moment curves that become peripheral.
Choose geodesic representatives of $\eta$ on the hyperbolic punctured surface downstairs.
Their inverse image in the universal cover is a locally finite family of disjoint lines.
Its dual graph is a tree: it is connected because a compact path between two complementary regions crosses only finitely many lines, and each edge separates because its defining line separates the disc.
The vertices parametrize lifts of $\eta$ with no repeated image, and edges parametrize lifts with one repeated image, bounding an annulus containing the extra point.
Deleting either repeated curve gives the corresponding endpoint.
For a precise identification, moving the point through a complementary component is measured by a coset of that component's fundamental group, and moving it through a cut annulus is measured by a coset of the cyclic edge group.
These are exactly the vertices and edges of the Bass--Serre tree of the cut surface.
The isotopy classification and its compatibility with face maps are \citet[Theorem 7.1 and Section 7.2]{KentLeiningerSchleimer2009}.
Its hypothesis is satisfied because a surface admitting $\eta$ has $3g-3+n\geq1$.

A disappearing curve bounds a disc containing the extra point and precisely one original mark.
At most one can occur in a multicurve, and it cannot coexist with a repeated-image annulus, since that annulus contains no original mark.
The nerve of the nonperipheral refinement poset is the barycentric subdivision of the Bass--Serre tree.
Each refinement containing a disappearing curve is comparable only with its unique nonperipheral submulticurve, so it contributes a new vertex and a single edge to that nerve.
Thus the full nerve is obtained by attaching leaves to a tree and is contractible.

For a fixed nonempty $\sigma$, cut the surface along its curves.
Every component without the extra point has a uniquely specified refinement, since forgetting is the identity there.
In the component containing that point, cap the cut boundary circles by labelled punctures.
If that component remains stable after forgetting, the preceding argument applies to the additional required multicurve in this punctured surface.
Boundary twists act trivially on isotopy classes of closed curves, so capping the boundary changes none of these refinements.
A newly added curve that becomes parallel to a boundary is one of the peripheral leaves already considered.
If the component becomes unstable, it is a pair of pants, has no essential refinement and contributes a singleton.
Consequently $P(\eta;\sigma)$ is a product of singleton factors and one contractible poset.
\end{proof}

\begin{proof}[Properness in Theorem~\ref{thm-exit-main}]
Lemma~\ref{lem-exit-incoming} proves that all incoming lifting categories of $Q$ have contractible nerves.
They are, after opposition, the outgoing lifting categories of $F$.
This is precisely $W_\infty$-properness.
\end{proof}

\begin{corollary}\label{cor-exit-kan}
\begin{enumerate}
\item[(a)] Let $\mathcal V$ be an $\infty$-category with small limits and $X:N\E_{g,n+1}\to\mathcal V$ a functor.
For every object $\tau$ of $\E_{g,n}$, restriction to the strict fibre gives an equivalence
\[
 (\operatorname{Ran}_QX)(\tau)\simeq\lim_{Q^{-1}(\tau)}X .
\]
\item[(b)] For an object $\sigma$ of $\E_{g,n+1}$ the left Kan extension of $\Hom(\sigma,-)$ along $Q$, with values in spaces, is $\Hom(q\sigma,-)$, while the colimit of $\Hom(\sigma,-)$ over $Q^{-1}(\tau)$ is the disjoint union, over the arrows $\beta:q\sigma\to\tau$, of the classifying spaces of the categories $L_Q^+(\sigma,\beta)$.
Left Kan extensions along $Q$ of functors to spaces are computed on strict fibres if and only if $(g,n)=(0,3)$.
\end{enumerate}
\end{corollary}
The right-Kan formula follows by identifying the comma categories for the strict-fibre inclusion with incoming lifts. For the left-Kan formula, a covariant representable detects the noncontractible bridge component.
\begin{proof}
Put $A=\E_{g,n+1}$ and $B=\E_{g,n}$.
The comma category $(\tau\downarrow Q)$ has objects $(\rho,\beta)$ with
$\beta:\tau\to Q\rho$, and an arrow $h:(\rho,\beta)\to(\rho',\beta')$
satisfies $Q(h)\beta=\beta'$.
The pointwise formula for the right Kan extension is
\[
 (\operatorname{Ran}_QX)(\tau)
 \simeq\lim_{(\tau\downarrow Q)}X(\rho).
\]
Here one uses Kan extensions along general functors, as in
\citet[Definition 4.3.3.2 and Proposition 4.3.3.7]{Lurie2009},
with opposite categories for the right Kan extension.

(a) Let $j:Q^{-1}(\tau)\to(\tau\downarrow Q)$ send $\rho$ to
$(\rho,\id_\tau)$.
For $(\sigma,\beta)$ in this comma category, the category
$(j\downarrow(\sigma,\beta))$ has objects
$f:\rho\to\sigma$ with $Q\rho=\tau$ and $Qf=\beta$;
its morphisms are exactly the triangles defining
$L_Q^-(\sigma,\beta)$.
Lemma~\ref{lem-exit-incoming} makes its nerve contractible.
Applying Joyal's Theorem A to $j^{\op}$
\citep[Theorem 4.1.3.1]{Lurie2009} shows that $j$ is initial.
Restriction along $j$ therefore preserves the displayed limit, proving (a).

(b) Write $h_\sigma=\Hom_A(\sigma,-)$, regarded as a functor to the
$\infty$-category $\mathcal S$ of spaces.
The covariant Yoneda lemma and the Kan-extension adjunction give, for every
$Y:NB\to\mathcal S$,
\begin{align*}
 \operatorname{Map}(\operatorname{Lan}_Q h_\sigma,Y)
 &\simeq\operatorname{Map}(h_\sigma,Y\circ Q)\\
 &\simeq Y(Q\sigma)
 \simeq\operatorname{Map}(\Hom_B(Q\sigma,-),Y).
\end{align*}
The mapping spaces are in the corresponding functor categories.
Thus $\operatorname{Lan}_Qh_\sigma\simeq\Hom_B(Q\sigma,-)$.

The colimit in spaces of the set-valued functor
$h_\sigma|_{Q^{-1}(\tau)}$ is the classifying space of its category of
elements. An object of that category is an arrow $f:\sigma\to\rho$
with $Q\rho=\tau$.
Every morphism preserves $\beta=Qf$, since it lies over $\id_\tau$.
The category therefore decomposes as the disjoint union of
$L_Q^+(\sigma,\beta)$ over $\beta:Q\sigma\to\tau$.
Under the comparison with the left Kan extension, its $\beta$-component
maps to the point $\beta$ of the discrete space $\Hom_B(Q\sigma,\tau)$.
A bridge smoothing supplies a component $B\Z\simeq S^1$
by Corollary~\ref{cor-exit-classification}, so this comparison is not an
equivalence when $(g,n)\ne(0,3)$.

Conversely, the inclusion $Q^{-1}(\tau)\to(Q\downarrow\tau)$ has, over
$(\sigma,\beta)$, the comma category $L_Q^+(\sigma,\beta)$.
For $(g,n)=(0,3)$ these categories are contractible, so Joyal's Theorem A
makes the inclusion final. The pointwise colimit formula then computes
all left Kan extensions to spaces on strict fibres, as asserted.
\end{proof}

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, proved Theorem~\ref{thm-exit-main}, Lemmas~\ref{lem-exit-category} and~\ref{lem-exit-stabilization}, Propositions~\ref{prop-exit-presentation} and~\ref{prop-exit-locality}, Corollary~\ref{cor-exit-classification}, Lemma~\ref{lem-exit-incoming}, and the explicit proof of Corollary~\ref{cor-exit-kan}, and wrote the body of the paper. Claude Opus~5.5 (Anthropic) at effort max added Corollary~\ref{cor-exit-kan}. Gemini~4 Neon (Google) at extra high effort proofread the whole paper. No human has checked this paper. To the extent that rights exist in it, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.

\end{document}